\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathcal T}
\newcommand{\Nb}{\mathcal N}
\newcommand{\X}{\mathbf X}
\DeclareMathOperator{\Poi}{Poi}

\DeclareMathOperator{\inn}{int}
\DeclareMathOperator{\tr}{tr}

\title{The Discrete-Time Hawkes Process with Memory Three:\\ Classification up to a Null Set}
\hypersetup{pdftitle={The Discrete-Time Hawkes Process with Memory Three: Classification up to a Null Set},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $X_n$ be a Poisson variable with mean $(aX_{n-1}+bX_{n-2}+cX_{n-3}+\lambda)_+$ given the past, where $a,b,c$ are real and $\lambda>0$. This is a discrete-time Hawkes process with memory three, and negative coefficients model inhibition. We treat the case that was open, $c>0$ with $a$ and $b$ of opposite sign, up to a null set. Together with known results it follows that for all $(a,b,c)$ outside a set of volume zero without interior points the chain is either geometrically ergodic or transient, and the answer does not depend on $\lambda$.
\begin{itemize}[leftmargin=1.5em]
\item If $x^3-ax^2-bx-c$ has a real root larger than $1$, the chain is transient.
\item If $a<0$ and $ab+c\le0$, the threshold is $b=1$.
\item Otherwise let $r$ be the largest real root. If $c\le r^3$, the threshold is $r=1$.
\item If $c>r^3$ in the remaining case, the deterministic map that describes large counts acts on directions as a monotone circle map. The chain is transient if the growth rate $\chi$ of its attracting pattern is positive, and geometrically ergodic if $\chi<0$. For many patterns the boundary $\chi=0$ is an explicit algebraic surface.
\end{itemize}
Patterns that repel do not matter, whatever their growth rate, since the Poisson noise drives the chain away from them in logarithmic time.
\end{abstract}

\section{Introduction}

Hawkes processes model events that make later events more or less likely, for example the spikes of a neuron. We study the discrete-time version of~\cite{C2,C1} with memory three. Let $a,b,c\in\R$ and $\lambda>0$, and let $x_+=\max(x,0)$. Given the past, $X_n$ is a Poisson variable with mean
\begin{equation}\label{model}
(aX_{n-1}+bX_{n-2}+cX_{n-3}+\lambda)_+ .
\end{equation}
The state $\X_n$ is the triple of the last three counts, newest first, and $0=(0,0,0)$. From every state $0$ is reached in three steps with positive probability, and the chain is aperiodic. It is \emph{geometrically ergodic} if there is a stationary law and the chain converges to it exponentially fast from every state. It is \emph{transient} if, started at $0$, it never returns to $0$ with positive probability.

The long-term behaviour is known for memory two except on a boundary curve~\cite{C2}. For memory three, sufficient conditions are given in~\cite{C1}, where a full classification is left open. The case $c<0$ is treated in~\cite{S}, up to one surface. We treat the remaining sign patterns. Let
\[
P(x)=x^3-ax^2-bx-c,\qquad r=\text{the largest real root of }P .
\]
When the counts are large, the process follows the \emph{fluid map}
\[
F(x_1,x_2,x_3)=(l(x)_+,x_1,x_2),\qquad l(x)=ax_1+bx_2+cx_3,\qquad x\in C=[0,\infty)^3 .
\]

\begin{theorem}\label{main}
For every $\lambda>0$ the chain is geometrically ergodic or transient as in Table~\ref{tab}. The coefficients $(a,b,c)$ that are not decided there form a Lebesgue null set with empty interior.
\end{theorem}

\begin{table}[ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{6.1cm}>{\raggedright\arraybackslash}p{3.2cm}>{\raggedright\arraybackslash}p{3.1cm}l}
\toprule
coefficients & geometrically ergodic & transient & source\\
\midrule
$c<0$ & $b<1$, no real root of $P$ in $[1,\infty)$ & $b>1$ or a real root $>1$ & \cite{S}\\
$c=0$ & \multicolumn{2}{l}{memory two, see~\cite{C2}} & \cite{C2}\\
$c>0$, $a,b\ge0$ & $a+b+c<1$ & $a+b+c>1$ & \cite{C1}\\
$c>0$, $a,b\le0$, not both $0$ & $c<1$ & $c>1$ & \cite{C1}, Prop.~\ref{zero}\\
$c>0$, $a<0<b$, $ab+c\le0$ & $b<1$ & $b>1$ & \cite{S,C1}, Thm.~\ref{A}\\
$c>0$, $ab<0$, $c\le r^3$, and $ab+c>0$ if $a<0$ & $r<1$ & $r>1$ & Thms.~\ref{A}, \ref{B}\\
$c>0$, $ab<0$, $c>r^3$, and $ab+c>0$ if $a<0$ & $\chi<0$ & $\chi>0$ & Thm.~\ref{D}\\
\bottomrule
\end{tabular}
\caption{The classification. The growth rate $\chi$ is defined in Theorem~\ref{D}.}
\label{tab}
\end{table}

We call the two sign patterns with $c>0$ and $ab<0$ \emph{case~I} ($a<0<b$) and \emph{case~II} ($b<0<a$).

\begin{theorem}[a root above one]\label{A}
Let $c>0$ and $ab<0$. If $P$ has a real root larger than $1$, in particular if $a+b+c>1$, the chain is transient.
\end{theorem}

\begin{theorem}[dominated part]\label{B}
Let $c>0$, $ab<0$, $r<1$ and $c\le r^3$, and in case~I also $ab+c>0$. Then the chain is geometrically ergodic.
\end{theorem}

For three real roots in case~II the condition $c\le r^3$ always holds. Otherwise it is equivalent to $b+ac^{1/3}\ge0$.

To state the main result, let $\T$ be the set of directions of $C\setminus\{0\}$. It is a triangle in the projective plane, with the vertices $e_1,e_2,e_3$. For $c>0$ and $ab<0$ we have $F(x)\ne0$ for $x\neq0$, so $F$ acts on $\T$. A \emph{cycle} is a periodic direction, $F^qx=\rho x$ with $\rho>0$, together with its images, and its \emph{growth} is $q^{-1}\ln\rho$. The growth of an $F$-invariant probability measure $\nu$ on $\T$ is $\int\ln(|Fx|/|x|)\,d\nu$.

\begin{theorem}[rotating part]\label{D}
Let $c>0$, $ab<0$ and $c>r^3$, and in case~I also $ab+c>0$. The sets $F^n(\T)$ decrease to a compact convex set $K$ whose interior contains the direction $p=(r^2,r,1)$. The map $F$ sends the closed curve $\partial K$ onto itself, and $f=F|_{\partial K}$ is a monotone circle map of degree one. Every $f$-invariant measure has growth larger than $\ln r$, so the chain is transient for $r\ge1$. Let $\omega$ be the rotation number of $f$.
\begin{enumerate}[(i)]
\item If $\omega$ is irrational, $f$ has one invariant measure. Let $\chi$ be its growth.
\item If $\omega$ is rational and $f$ is constant on some arc, then there is exactly one cycle, or there are two cycles of which one attracts and one repels, or all cycles have the same growth. Let $\chi$ be the growth of the only or the attracting cycle, or the common growth.
\item If $\omega$ is rational and $f$ is constant on no arc, suppose that all cycles are attracting or repelling with a derivative different from $1$, and that none contains a direction with $l=0$. Let $\chi$ be the largest growth of an attracting cycle.
\end{enumerate}
In all three cases the chain is transient if $\chi>0$ and geometrically ergodic if $\chi<0$.
\end{theorem}

In case (iii) the additional condition excludes only a null set. The next theorem gives $\chi$ explicitly for many parameters.

\begin{theorem}[explicit boundaries]\label{Cthm}
Let $c>0$ and $ab<0$. Put $g_{-2}=g_{-1}=0$, $g_0=1$ and $g_n=ag_{n-1}+bg_{n-2}+cg_{n-3}$.
\begin{enumerate}[(i)]
\item Let $a>0>b$, and for some $k\ge2$ let $g_1,\dots,g_{k-1}>0>g_k$ and $bg_{k-1}+cg_{k-2}<0$. The chain is geometrically ergodic if $cg_{k-1}<1$ and transient if $cg_{k-1}>1$.
\item Let $a<0<b$, $d=ab+c>0$, $ad+b^2<0$ and $ab(d+c)+cd<0$. The chain is geometrically ergodic if $b(ab+2c)<1$ and transient if $b(ab+2c)>1$.
\end{enumerate}
\end{theorem}

In (i) the attracting pattern consists of $k$ positive values and two zeros. For $k=2$ the region is $a^2+b<0$, $ab+c<0$, and the boundary is $ac=1$, which is contained in~\cite{S}. For $k=3$ the region is $a^2+b>0$, $a^3+2ab+c<0$, $b(a^2+b)+ac<0$, and the boundary is $c(a^2+b)=1$. In (ii) the pattern is $0,+,0,+,+$.

\begin{corollary}[shape of the boundary]\label{shape}
Let $c>0$ and $ab<0$. For all such $(a,b,c)$ outside a null set there is one critical $s^*>0$ such that for the coefficients $(sa,s^2b,s^3c)$ the chain is geometrically ergodic for $0<s<s^*$ and transient for $s>s^*$.
\end{corollary}

\paragraph{Ideas.} The image of a convex set of directions under $F$ is again convex in the cases that matter (Lemma~\ref{convex}). For $c>r^3$ the direction $p$ repels, and all other directions end up on the boundary of a convex set, where $F$ acts like a rotation that may be constant on one arc. For such maps the long-term patterns are known: one invariant measure, or cycles that attract or repel. The fluid map alone might not decide the chain: we do not exclude that a repelling cycle has positive growth while the attracting ones have negative growth. The Poisson noise has the size of the square root of the counts, and if the counts grow along a repelling cycle, the cycle magnifies the noise by a factor per period that is larger than the square root of the growth factor of the counts. So the chain leaves the neighbourhood of a repelling cycle after a time of the order of the logarithm of its size (Lemma~\ref{leave}).

\paragraph{Scope and related work.} All statements about~\cite{C1} refer to version~1 of the arXiv paper. Counts are Poisson, and $\lambda>0$ stands inside the positive part. The undecided set consists of critical sets and of the parameters in Theorem~\ref{D}(iii) for which the condition there fails and that are not decided by the growth of all cycles; it is described in Section~\ref{undecided}. On some critical surfaces the behaviour depends on $\lambda$, see~\cite{S}. In general $\chi$ is not given in closed form, but it can be computed by iterating $F$. To our knowledge the classification for $c>0$ and $ab<0$ is new, apart from the parts attributed above.

\section{Notation and tools}

Write $|x|=|x_1|+|x_2|+|x_3|$ and $Ax=(l(x),x_1,x_2)$, and let $A_0$ be the matrix $A$ with the first row replaced by $0$. So $F(x)=Ax$ if $l(x)\ge0$ and $F(x)=A_0x$ if $l(x)\le0$. If $l(x)<0$, we say that the orbit is \emph{truncated} at $x$. Let $E_i=\{x_i=0\}\subset\T$. Then $F(x)\in E_1$ if and only if $l(x)\le0$. We use the same letter for a point of $C$ and its direction. We have $Ap=rp$ for $p=(r^2,r,1)$, and $r>0$ since $P(0)=-c<0$.

Let $\Gamma=\lim_n\max\{|F^nx|:x\in C,|x|=1\}^{1/n}$. Since $\ln(|Fx|/|x|)$ is continuous on the compact space $\T$,
\begin{equation}\label{var}
\ln\Gamma=\max_\nu\int_\T\ln\frac{|Fx|}{|x|}\,d\nu(x),
\end{equation}
where $\nu$ runs through the $F$-invariant probability measures on $\T$. If $\Gamma<1$, all fluid orbits tend to $0$, and then the chain is geometrically ergodic by the fluid criterion~\cite[Theorem~4]{S}.

\paragraph{Scaling.} The change of variables $x_n\mapsto s^nx_n$ turns the fluid map for $(a,b,c)$ into that for $(sa,s^2b,s^3c)$. On directions it is a fixed projective map. So signs of $l$ along orbits are kept, all growths increase by $\ln s$, and $r$ is multiplied by $s$.

\begin{lemma}[Pringsheim]\label{prings}
Let $x\in C\setminus\{0\}$ be never truncated. Then the sequence of values is a nonnegative solution of the linear recursion, and its exponential growth rate is a positive root of $P$. If $r$ is the only positive root, the solution has a nonzero component at $r$ and no component at roots of larger modulus.
\end{lemma}
\begin{proof}
The generating function is rational, it is not a polynomial since $c\ne0$, and its coefficients are nonnegative. By Pringsheim's theorem its radius of convergence is a singularity, hence the inverse of a positive root.
\end{proof}

Put $w=(1,\,r-a,\,c/r)$ and $W(x)=w\cdot x$. Since $r^2-ar-b=c/r$, we have $wA=rw$, so with $l_-=\max(-l,0)$
\begin{equation}\label{W}
W(Fx)=rW(x)+l(x)_-\ge rW(x).
\end{equation}

\begin{lemma}\label{Wpos}
Let $c>0$ and $ab<0$, and in case~II let $r$ be the only real root of $P$. Then $W(F^nx)>0$ for all $x\in\T$ and all large $n$, and this $n$ can be chosen uniformly in $x$.
\end{lemma}
\begin{proof}
In case~I $w$ has positive coordinates. In case~II let first $x=(0,1,t)$ or $x=e_3$. If $l(x)\le0$, then $x=(0,1,t)$ and $F(x)=e_3$ with $W(e_3)=c/r>0$. If $l(x)>0$ and $x\ne e_3$, then $t>|b|/c$ and $W(x)=r-a+ct/r>(r^2-ar-b)/r=c/r^2>0$. Now let $W(x)\le0$ for a general $x$. If the orbit is truncated at some time, the next state is in $E_1$, and $W>0$ at that state or the next. If it is never truncated, Lemma~\ref{prings} gives a contradiction: for $W(x)=0$ there is no component at $r$, the only positive root. For $W(x)<0$ the coefficient of $r^n$ is negative. If the other two roots have modulus at most $r$, the averages of $x_nr^{-n}$ tend to a negative number. If they have larger modulus, their component vanishes by Lemma~\ref{prings}, and the orbit is a negative multiple of $(r^n)$. By~\eqref{W} $W>0$ persists. So the open sets $\{x\in\T:W(F^nx)>0\}$ increase to $\T$, and the claim follows by compactness.
\end{proof}

\begin{lemma}[robust growth]\label{robust}
Let $D\subset C$ be a closed cone and $J\ge1$ such that $F^J(D\setminus\{0\})$ lies in the interior of $D$ relative to $C$ and $|F^Jx|\ge2|x|$ on $D$. Suppose that from $0$, without a return to $0$, the chain can reach states in $D$ of arbitrarily large size. Then it is transient.
\end{lemma}
\begin{proof}
The map $F$ is Lipschitz and the noise has variance at most $C(|x|+1)$, so by induction $\E_x|\X_J-F^Jx|^2\le C(|x|+1)$. By compactness the distance from $F^Jx$ to $C\setminus D$ is at least $\delta|x|$ for $x\in D$. So for large $x\in D$, $\X_J\in D$ and $|\X_J|\ge\frac32|x|$ with probability at least $1-C/|x|$. A visit to $0$ within these $J$ steps followed by $|\X_J|\ge\frac32|x|$ has probability at most $C/|x|$ as well, since the size after at most $J$ steps from $0$ has bounded mean. Along the growth the failure probabilities $C(3/2)^{-k}/|x|$ have a sum smaller than $\frac12$ if $|x|$ is large.
\end{proof}

\paragraph{Reaching a cycle.} Let a cycle contain a zero, let $u$ be the value before it and $v$ the value after it. If $u=0$ the cycle contains $e_1$, and if $v=0$ it contains $e_3$ and then $e_1$, since $c>0$. The states $(N,0,0)$ are reached from $0$ in one step. If $u,v>0$, the state after $v$ is $(v,0,u)$. In case~I one draws first a large value, then $0$, and then any positive value, since the argument $bu+\lambda$ is positive. In case~II one draws a large value near a multiple of $v$ and then any value $v'$, since $av+\lambda>0$, and obtains the next state $(v',v,0)$ of the cycle. So large states close to the direction of some point of the cycle are reached from $0$ without a return to $0$.

\section{A root above one: proof of Theorem~\ref{A}}

Since $P(1)=1-a-b-c$, $a+b+c>1$ gives a root larger than $1$. Let $r>1$.

\emph{Case~I.} All coordinates of $w$ are positive. So $W$ is a norm on $C$, and by~\eqref{W} $F^J$ enlarges it by $r^J$. Lemma~\ref{robust} applies with $D=C$ and large $J$.

\emph{Case~II, $r$ the only real root.} By Lemma~\ref{Wpos} and compactness there are $J_0$ and $\kappa>0$ with $W(F^{J_0}x)\ge\kappa|F^{J_0}x|$ for all $x\in C$. Let $0<\kappa'<\min(\kappa/2,1)$ and $D=\{x\in C:W(x)\ge\kappa'|x|\}$. For $x\in D$ and large $J$ we have $W(F^Jx)\ge\kappa|F^Jx|\ge2\kappa'|F^Jx|$, and $|F^Jx|\ge W(F^Jx)/\max_i|w_i|\ge c'r^J\kappa'|x|\ge2|x|$. The states $(N,0,0)$ lie in the interior of $D$, since $W(e_1)=1>\kappa'$. Lemma~\ref{robust} applies.

\emph{Case~II, three real roots.} By the signs of the coefficients of $P$ they are all positive, and $r$ has maximal modulus. We use~\cite[Lemma~8]{S}: if $r>1$ is a real root of maximal modulus and multiplicity $\mu$, then the chain is transient if it can reach large states close to the direction of $(u_0,u_{-1},u_{-2})$, $u_n=(n+3)^{\mu-1}r^n$, without a return to $0$, and every other root of modulus $r$ has multiplicity at most $\mu$. The last condition holds, since all roots are positive. We draw a large value $N$, then a value near $u_{-1}N/u_{-2}$, then one near $u_0N/u_{-2}$. The argument of the second is $aN+\lambda>0$. That of the third is a positive multiple of $au_{-1}+bu_{-2}$ up to $\lambda$. This is positive, since $ar+b=r^2-c/r>0$ for $\mu=1$ (the product $c/r$ of the other two roots is smaller than $r^2$), $2ar+b=3r^2$ for $\mu=2$ and $4ar+b=9r^2$ for $\mu=3$.\qed

\section{Convexity}

\begin{lemma}\label{convex}
In case~II, and in case~I with $ab+c>0$, every $Q_n=F^n(\T)$ is convex, and $Q_{n+1}=AQ_n\cap\T$. So $K=\bigcap_nQ_n$ is compact and convex, and $K=F(K)=AK\cap\T$.
\end{lemma}
\begin{proof}
We work with the cones over the sets. Let $Q=Q_n$ be convex. If $y\in AQ\cap C$, then $y=Ax=F(x)$ with $x\in Q$. So $AQ\cap C\subset F(Q)$, and we have to show that for $x\in Q$ with $l(x)<0$ the point $(0,x_1,x_2)$ lies in $AQ$.

If $e_3\in Q$, then $e_1\in AQ$, and $(0,x_1,x_2)=Ax+|l(x)|e_1\in AQ$. Let $e_3\notin Q$; in particular $n\ge1$. Then the ratio $s(x)=x_2/x_1\in[0,\infty]$ is defined on $Q$. Suppose that the largest and the smallest value of $s$ on $Q$ are attained at points $x',x''$ with $l\ge0$. Then the segment from $Ax'$ to $Ax''$ contains a point $y$ with $y_1\ge0$ and $(y_2,y_3)$ proportional to $(x_1,x_2)$, and the segment from $Ax$ to a multiple of $y$ contains a multiple of $(0,x_1,x_2)$, which proves the claim.

If $Q\cap E_1=\emptyset$, then $Q_{n+1}\subset Q_n$ does not meet $E_1$, so $l>0$ on $Q$ and there is nothing to prove. Let $Q\cap E_1\neq\emptyset$.

\emph{Largest value.} It is $s=\infty$, attained at some $x=(0,x_2,x_3)$ with $x_2>0$. In case~I $l(x)=bx_2+cx_3>0$. In case~II $l(x)\le0$ would give $F(x)=e_3\in Q_{n+1}\subset Q$, a contradiction.

\emph{Smallest value.} We show that $s=0$ is attained at a point with $l>0$. The set $Q_{n-1}\supset Q_n$ meets $E_1$ at some $(0,y,z)$. Its image is $(u,0,y)$ with $u=(by+cz)_+$. In case~II, $l(u,0,y)=au+cy>0$, also for $y=0$. In case~I, if $e_2\in Q_{n-1}$, then $F(e_2)=(b,0,1)\in Q_n$ with $l=ab+c>0$. If $e_2\notin Q_{n-1}$, then $u>0$, and $l(u,0,y)\le0$ would give $e_2=F(u,0,y)\in Q_{n+1}\subset Q_{n-1}$, a contradiction.

The statements on $K$ follow, since the $Q_n$ are compact and decreasing and $A$ is injective.
\end{proof}

\section{The dominated part: proof of Theorem~\ref{B}}

We show that $\Gamma=r$.

\emph{Case~II, three real roots.} They are positive, so the $g_n$ of Theorem~\ref{Cthm} are positive, being complete symmetric functions of the roots, and $c\le r^3$. Consider the state $(0,x,y)$ after a truncation. If $bx+cy\le0$, the next states are $(0,0,x)$ and $(cx,0,0)$, and the values after that are $cxg_n>0$. If $bx+cy>0$, then $x=0$, where the next state is a multiple of $e_1$ as before, or $y>x|b|/c$. In the latter case the values without truncation are
\[
x(g_{n+1}-ag_n)+cyg_{n-1}\ge x(g_{n+1}-ag_n-bg_{n-1})=cxg_{n-2}\ge0\qquad(n\ge1),
\]
so there is no further truncation. Thus every orbit has at most two truncations, and $|F^nx|\le C(n+1)^6r^n|x|$.

\emph{Otherwise} $r$ is the only positive root of $P$: in case~I by the rule of signs, and in case~II since the other roots are not real. So $c\le r^3$ if and only if $P(c^{1/3})\le0$, which means $b+ac^{1/3}\ge0$. The other roots satisfy $z_1z_2=c/r$. If they are real, which happens only in case~I, they are negative, and
\begin{equation}\label{same}
0<ab+c=-(z_1+z_2)(r+z_1)(r+z_2)
\end{equation}
shows that their moduli lie strictly on the same side of $r$. So both moduli are smaller than $r$ if $c<r^3$ and larger than $r$ if $c>r^3$, and for $c=r^3$ the roots are not real and have modulus $r$.

By Lemma~\ref{Wpos} $Q_n\subset\{W>0\}$ for large $n$, so $K\subset\{W>0\}$. In the affine chart $W=1$ with origin $p$ the map $A$ acts as a linear map $B$ of the plane with the eigenvalues $z_1/r$ and $z_2/r$. The set $K$ is compact in this chart, and $K\subset BK$ by Lemma~\ref{convex}.

If $c<r^3$, then $B^{-1}$ expands in an adapted norm and maps the bounded set $K$ into itself. So $K=\{p\}$. Every invariant measure lives on $K$, and~\eqref{var} gives $\Gamma=r$.

If $c=r^3$, then $|\det B|=1$, and $B$ is conjugate to a rotation by an angle that is not a multiple of $\pi$. If $K$ has interior points, then $K\subset BK$ with equal areas gives $BK=K$. If $K$ has no interior points, it is a point or a segment; a segment is impossible, because $BK$ would be a segment of the same length in the adapted norm, hence equal to $K$. So $AK=K\subset\T$ in all cases, $l\ge0$ on $K$, and $W(Fx)=rW(x)$ there. So every invariant measure has the growth $\ln r$, and $\Gamma=r$.\qed

\section{The circle map}\label{circle}

Let $c>r^3$, and in case~I let $ab+c>0$. By Section~5 $r$ is the only positive root, and the other two roots have modulus larger than $r$. So $B$ expands. We prove the first part of Theorem~\ref{D}.

\paragraph{The direction $p$ repels.} Since $p$ is an interior point of $\T$, there is a small open ellipse $\Nb$ about $p$ with $\overline\Nb\subset A\Nb$ and $\overline\Nb\subset\inn\T$. By induction $\Nb\subset Q_n$ for all $n$, so $\Nb\subset K$. A point of $\overline\Nb$ is an interior point of $\T$, so its only preimage under $F$ is its image under $A^{-1}$, which lies in $\Nb$. Hence
\begin{equation}\label{away}
F(\T\setminus\Nb)\cap\overline\Nb=\emptyset .
\end{equation}
An orbit that starts in $\T\setminus\{p\}$ is truncated at some time: otherwise Lemma~\ref{prings} excludes components at the other roots, and the start is $p$. Since $F(x)=p$ only for $x=p$, such an orbit meets $E_1$ infinitely often.

\paragraph{The map on the boundary.} Let $x\in\partial K$. Then $Ax\in\partial(AK)$. If $Ax\in\T$, then $Ax\in AK\cap\T=K$, and $Ax\in\partial K$, since $\inn K\subset\inn AK$. If $Ax\notin\T$, then $F(x)\in E_1\cap K\subset\partial K$. So $F(\partial K)\subset\partial K$. The map $A$ is a homeomorphism from $\partial K$ to $\partial(AK)$ that keeps the orientation, since $\det A=c>0$. The map $F$ is $A$ followed by the projection of $\{y_1<0\}$ along the lines through $e_1$ to $E_1$. For $y\in\partial(AK)$ with $y_1<0$ the projection lies in $AK$, so $y$ is the end point of the chord of $AK$ on its line through $e_1$ that is farther from $\T$, or this chord lies in $\partial(AK)$. So along the arc $\partial(AK)\cap\{y_1<0\}$ the projection is monotone. Therefore $f$ is a monotone map of degree one, and it is onto.

\paragraph{Invariant measures.} Let $\nu\ne\delta_p$ be an ergodic $F$-invariant probability measure on $\T$. It lives on $K$, and almost every orbit meets $E_1\cap K\subset\partial K$ and stays in $\partial K$ afterwards. So $\nu(\partial K)=1$, and
\begin{equation}\label{gam}
\ln\Gamma=\max(\ln r,\ \text{largest growth of an }f\text{-invariant measure}).
\end{equation}

\paragraph{Growth above $\ln r$.} By the proof of Lemma~\ref{Wpos} $W>0$ on the support of every $f$-invariant measure $\nu$: in case~I everywhere, and in case~II after the first visit to $E_1$. So $\ln(|x|/W(x))$ is bounded there, and by~\eqref{W} the growth of $\nu$ is $\int\ln(W(Fx)/W(x))\,d\nu\ge\ln r$. Equality would mean that $l\ge0$ almost surely along the orbits, and then the orbits would be equal to $p$.

\paragraph{Breaks and flat pieces.} We have $l(p)>0$, and $l<0$ somewhere on $\partial K$. So the line $l=0$ meets $\partial K$ in two points. In the direction $e_2\to e_3\to e_1$ let $c_2$ be the point where $l$ changes from $+$ to $-$, and $c_3$ the one where it changes from $-$ to $+$. Off these two \emph{breaks} $f$ is projective with the matrix $A$ or $A_0$. Put
\[
\Phi=E_1\cap K\cap\{l\le0\}\ \text{(case II)},\qquad\Phi=E_2\cap K\cap\{l\le0\}\ \text{(case I)} .
\]
If $\Phi\ne\emptyset$, then $f(\Phi)=e_3$ in case~II and $f(\Phi)=e_2$ in case~I. In case~II $\Phi$ is the arc $[F(c_2),c_3]$: the arc $[c_2,c_3]$ is mapped to $E_1$ and $F(c_2)$ is the end point of $E_1\cap K$ on the side of $e_2$, and $l$ increases on $E_1$ from $e_2$ to $e_3$. In case~I $\Phi$ is the arc $[c_2,F^2(c_3)]$: $F(c_3)$ is the end point of $E_1\cap K$ on the side of $e_3$, it is mapped to the end point of $E_2\cap K$ on the side of $e_1$, and $l$ decreases on $E_2$ from $e_3$ to $e_1$. In both cases the other end of $\Phi$ is a break, since $l$ is positive somewhere on $E_1\cap K$ or $E_2\cap K$: in case~II $l\le0$ on all of $E_1\cap K$ would give $e_3\in E_1\cap K$, but $l(e_3)=c>0$. In case~I $l\le0$ on all of $E_2\cap K$ would give $e_2\in K$ and $F(e_2)=(b,0,1)\in E_2\cap K$, but $l(b,0,1)=ab+c>0$.

\begin{lemma}\label{flat}
The set $E_1\cap K$ has positive length, and the maximal arcs of positive length on which $f$ is constant are exactly the arcs of $\Phi$ of positive length.
\end{lemma}
\begin{proof}
\emph{Positive length.} Let $x\in\partial K\setminus E_1$, and $y=A^{-1}x$, which lies in $K$ because $K\subset AK$. If $y$ were an interior point of $K$, then $x$ would be an interior point of $AK$, and since $K=AK\cap\T$, $x$ would lie on $E_2$ or $E_3$. Then $y_1=0$ or $y_2=0$, so $y\in\partial\T$, a contradiction. So $y\in\partial K$. In the chart $W=1$ the backward orbits under $A^{-1}$ converge to $p$ uniformly on $K$, and $p$ has a positive distance from $\partial K$. So they meet $E_1$ after at most some $J$ steps. Put $S_0=E_1\cap K$ and $S_{j+1}=AS_j\cap\T$. These sets are segments, points or empty, and $\partial K=S_0\cup\dots\cup S_J$. If $S_0$ were a point, $\partial K$ would be finite.

\emph{Flat pieces.} On $\{l\ge0\}$ $f$ is injective. So an arc $I$ on which $f$ is constant lies in $\{l\le0\}$, and $x_2/x_1$ is constant on $I$. So $I$ lies on a line $L$ through $e_3$. Suppose that $L=\{x_2=s_0x_1\}$ with $0<s_0<\infty$. We claim that $K$ has points strictly on both sides of $L$. If $e_3\notin K$, a point of $E_1\cap K$ has $x_2>0$, so $x_2/x_1=\infty$. It has $l>0$, since in case~II $l\le0$ would give $e_3\in K$. Its image has $x_2=0<x_1$. If $e_3\in K$, then $e_1=F(e_3)\in K$, and $E_1\cap K$ has a point with $x_2>0$ because of its positive length. So $L$ meets the interior of $K$, and $L\cap\partial K$ consists of two points, a contradiction. Hence $I\subset E_1$ or $I\subset E_2$. On $E_1$ in case~I and on $E_2$ in case~II we have $l>0$. So $I\subset\Phi$.
\end{proof}

\section{Cycles of the circle map}\label{cycles}

\begin{lemma}[uniform growth]\label{uniform}
If all $f$-invariant measures have positive growth, the chain is transient. If all have negative growth, it is geometrically ergodic.
\end{lemma}
\begin{proof}
On the compact set $\T\setminus\Nb$, which $F$ maps into itself by~\eqref{away}, all invariant measures live on $\partial K$. If their growth is positive, there is $J$ with $|F^Jx|\ge2|x|$ for all $x$ in the cone $D$ over $\T\setminus\Nb$. By~\eqref{away} Lemma~\ref{robust} applies, with the states $(N,0,0)$ as starting points. If all growths are negative, then $\ln r<0$, and $\Gamma<1$ by~\eqref{gam}.
\end{proof}

All growths are larger than $\ln r$, so the chain is transient for $r\ge1$. If $\omega$ is irrational, a monotone circle map of degree one has only one invariant measure, and Theorem~\ref{D}(i) follows from Lemma~\ref{uniform}.

Let $\omega$ be rational. Then all cycles have the same period $q$, and the points of a cycle divide $\partial K$ into $q$ arcs that $f$ permutes cyclically (each arc is mapped onto the next one). Let $J_0=[E,E^+]$ be one of these arcs, from a point $E$ of the cycle to its right neighbour. So every point of $\partial K$, in particular every break, lies in exactly one of the arcs $f^i(J_0)$, $0\le i<q$, up to end points. Every cycle contains a state with $l<0$, because otherwise Lemma~\ref{prings} gives $x=p$.

\paragraph{Pieces.} Let $f^q$ be given by one matrix $M$ on an arc $J$ that contains a fixed point of $f^q$. Then $M$ has a factor $A_0$, so its rank is at most $2$, and $f^q(J)$ is a point or lies on a line. If $f^q(J)$ is not a point and contains $J$, then $f^q|_J$ is an injective projective map of a segment. It is the identity or has at most two fixed points, counted with multiplicity.

\begin{lemma}\label{flatcase}
Let $\omega$ be rational, and let $\Phi$ have positive length. Then one of the following holds.
\begin{enumerate}[(a)]
\item There are exactly two cycles. One attracts from both sides, and the other is off the breaks and repels with a derivative larger than $1$.
\item There is exactly one cycle.
\item There are exactly two cycles, both off the breaks, one attracting from both sides with a derivative smaller than $1$, one repelling with a derivative larger than $1$. The growth of the first is larger.
\item All cycles have the same growth.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{A cycle has a point $E$ in the interior of $\Phi$.} Consider case~II. Then $E$ is the only point of the cycle in $\Phi=[d,c_3]$, $d=F(c_2)$, since $f$ is constant on $\Phi$, and $q\ge2$, since $f(E)=e_3\notin\Phi$. Let $E^-$ and $E^+$ be its neighbours in the cycle. On $[E,c_3]$ we have $f^q=E$. Since $d\in(E^-,E)$, there are one $b\in(c_3,E^+)$ and one $j\ge0$ with $f^j(b)=c_2$, where $j+1\le q-1$ is the index of the arc $[E^-,E]$. On $[b,E^+]$ the map $f^{j+1}$ takes values in $[d,E]\subset\Phi$, so $f^q=E^+$ there. On $[c_3,b]$ no iterate $f^i$, $i<q$, meets a break except at the end points. So $f^q$ is one projective map $m$ there, with $m(c_3)=E<c_3$ and $m(b)=E^+>b$. It has an odd number of fixed points, counted with multiplicity, hence exactly one, and the derivative there is larger than $1$. This is (a).

In case~I left and right are exchanged, and $g=F^2(c_3)$ takes the place of $d$: the arc $[E^-,E]$ contains one $b<c_2$ with $f^j(b)=c_3$, and $f^{j+2}$ maps $[E^-,b]$ into $[E,g]\subset\Phi$. This works if the index $j+2$ of the arc $[E,E^+]$ is at most $q-1$. The index is not $q$, which belongs to $[E^-,E]$ itself, where $q\ge2$ as $f(E)=e_2\notin\Phi$. The remaining possibility is $j=q-1$. Then $f$ maps $[E^-,E]$ to $[E,E^+]$, so $E^+=f(E)=e_2$. Since $l(e_2)>0$, the break $c_3$ lies between $g$ and $e_2$, hence in $[E,E^+]$. The map $f^2$ sends the arc that contains $c_3$ to the arc that contains $g$, which is the same arc. So $q=2$ and $F(e_2)=(b,0,1)$ is the direction of $E$, where $l<0$. But $l(b,0,1)=ab+c>0$.

\emph{A cycle meets $\Phi$ only at an end point $E$.} The same description gives one projective piece with at most two fixed points, and $E$ or its neighbour in the cycle is one of them, namely the neighbour if $E=d$ or $E=g$. For $E=c_2$ in case~I the index $j=q-1$ is excluded as before, since $l(E)=0$ and $ab+c>0$. If there is another fixed point, it repels with a derivative larger than $1$ and the cycle of $E$ attracts from both sides. This is (a). If there is none, we are in case (b).

\emph{No cycle meets $\Phi$.} Let $x^-$ and $x^+$ be the fixed points of $f^q$ next to $\Phi$ on its left and right. The orbits of both breaks meet $\Phi$, or start in it, so within one period they pass the arc $(x^-,x^+)$. The rest of the arc from $x^-$ to the next point of its cycle is one projective piece. If $x^-$ and $x^+$ belong to the same cycle, this is the only cycle, case (b). Otherwise the piece is a linear map $M$ of a plane that has both as eigenvectors. If both eigenvalues are equal, all points of the piece are fixed and have the same growth, case (d). If not, we use that no break lies on the cycle of $x^-$ or $x^+$, since the orbit of each break meets $\Phi$ and these cycles do not. So $f^q$ is one projective map near each of them, with a derivative different from $1$. The direction with the larger eigenvalue attracts and the other one repels. This is (c).
\end{proof}

\paragraph{Attraction in the triangle.} Suppose that a cycle attracts from both sides on $\partial K$, and let $E\in E_1$ be a state of it that follows a state with $l<0$. Directions of $\T$ near $E$ pass near that state one step before the end of the period, so they are in $E_1$ again after one period. If $E$ is an end point of $E_1\cap K$, the other side of $E$ in $E_1$ is attracted as well: $F^q$ is monotone on $E_1$ near $E$, and if it did not move the points on that side towards $E$, they would be fixed or would have complete backward orbits in $\T$, and would lie in $K$. So for a small closed neighbourhood $D$ of $E$ in $\T$ and large $k$, $F^{kq}(D)$ lies in the interior of $D$. If the growth of the cycle is positive, the size grows by a factor of at least $2$ for large $k$. Since large states close to the cycle are reached from $0$ (Section~2), Lemma~\ref{robust} shows:
\begin{equation}\label{attr}
\text{if a cycle attracts from both sides and has positive growth, the chain is transient.}
\end{equation}

\begin{lemma}[repelling cycles do not matter]\label{leave}
Let $r<1$. Suppose that $f$ has finitely many cycles, and that each of them is attracting from both sides with negative growth, or off the breaks and repelling with a derivative larger than $1$. Then the chain is geometrically ergodic.
\end{lemma}

This lemma is proved in the next section.

\begin{proof}[Proof of Theorem~\ref{D}]
Part (i) is done. Part (ii) follows from Lemma~\ref{flatcase}: in (b) and (d) use Lemma~\ref{uniform}, and in (a) and (c) use~\eqref{attr} for $\chi>0$ and Lemma~\ref{leave} for $\chi<0$, where $r<1$ because of $\ln r<\chi$. In (iii) there are finitely many cycles, since $f^q$ has on the arc $J_0$ only finitely many projective pieces, and fixed points with a derivative different from $1$ are isolated. At least one cycle attracts. Use~\eqref{attr} and Lemma~\ref{leave} again.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Cthm}]
(i) From $e_1$ the next values are $g_1,\dots,g_{k-1}>0$. The next two values are $0$, since $g_k<0$ and $bg_{k-1}+cg_{k-2}<0$. The state is then $(0,0,g_{k-1})$, and the next one is $cg_{k-1}e_1$. So $q=k+2$ and $\rho=cg_{k-1}$. The state before $(0,0,g_{k-1})$ is $E=(0,g_{k-1},g_{k-2})\in E_1$ with $l(E)<0$. An orbit that is truncated again and again excludes $c\le r^3$ for three real roots by Section~5. In the other cases with $c\le r^3$ we have $K=\{p\}$ or $l\ge0$ on $K$, which excludes the cycle as well. So $c>r^3$, and $E$ lies in $\Phi$ and is not the break $c_3$. By Lemma~\ref{flatcase} and its proof the cycle of $E$ is the attracting cycle or the only cycle, or all cycles have the same growth. So $\chi=q^{-1}\ln\rho$.

(ii) From $e_2=(0,1,0)$ the next states are $(b,0,1)$, $(d,b,0)$, $(0,d,b)$ since $ad+b^2<0$, and $(bd+cb,0,d)$ with $l=ab(d+c)+cd<0$, which gives $(0,b(d+c),0)$. So $q=5$ and $\rho=b(d+c)=b(ab+2c)$, which is positive, since $d+c>0$. The state $E=(b(d+c),0,d)$ lies in $E_2$ with $l(E)<0$. As before $c>r^3$, and $\chi=q^{-1}\ln\rho$.
\end{proof}

\section{Leaving a repelling cycle: proof of Lemma~\ref{leave}}

\paragraph{Reduction.} For $|x|>R$ let $S$ be the minimum of $C_0\ln|x|$ (rounded) and the first $n$ with $|\X_n|\le|x|^{1/2}$. We show that
\begin{equation}\label{claim}
\Pb_x(|\X_S|>|x|^{1/2})\le|x|^{-\kappa}
\end{equation}
with fixed $\kappa,C_0>0$ for all $|x|>R$, if $R$ is large. Let $V(x)=1+|x|^\eps$. We have $\E_x\sum_{n\le C_0\ln|x|}|\X_n|\le|x|^{C_1}$, so by H\"older's inequality
\[
\E_x\bigl[e^{\sigma S}V(\X_S)\bigr]\le C|x|^{\sigma C_0}\bigl(1+|x|^{\eps/2}+|x|^{\eps C_2-\kappa/2}\bigr)\le V(x),
\]
if first $\eps$ and then $\sigma>0$ are small and $R$ is large. Iterating these stopping times gives $\E_xe^{\sigma\tau}\le V(x)$ for the hitting time $\tau$ of the finite set $\{|x|\le R\}$. From this set $0$ is reached in three steps with probability bounded below, and $\E V(\X_3)$ is bounded. So the return time to $0$ has an exponential moment, and by Kendall's theorem~\cite{MT} the chain is geometrically ergodic.

\paragraph{Perturbed orbits.} Put $m=|x|^{1/2}$. As long as $|\X_n|>m$, the one-step error $|\X_{n+1}-F(\X_n)|$ exceeds $\delta|\X_n|$ with probability at most $Ce^{-c'm}$, where $c'$ depends on $\delta$. So up to a total probability of at most $|x|^{-1}$ the chain is a fluid orbit with relative errors at most $\delta$ per step, for $C_0\ln|x|$ steps. Let $\Nb$ be the neighbourhood of $p$ from Section~\ref{circle}, $G$ a union of neighbourhoods in $\T$ of the attracting cycles that some $F^k$ maps into its interior and on which the size falls by a fixed factor in $k$ steps, and $U$ the part of $E_1$ near a repelling cycle that is described in Step~4.

In $\Nb$ the size falls by a fixed factor per bounded number of steps, since $r<1$. So after $O(\ln|x|)$ steps the size is below $m$ or the chain has left $\Nb$, and by~\eqref{away} it does not come back. Let $U'\subset\T$ be a neighbourhood of the repelling cycles that is so small that a chain in $U'$ is after at most one period in $U$, or in $E_1$ outside $U$ with $|\varphi(x)|\le C_8\theta|x|$ as in Step~7. From outside $\Nb\cup U'$ the set $G\cup U'$ is reached in a bounded number of steps, by compactness, since every invariant measure on $\T\setminus\Nb$ lives on the cycles. Once in $G$, the chain stays there, and the size falls below $m$ in $O(\ln|x|)$ steps. It remains to treat $U$.

\paragraph{Step 0: the base point.} A repelling cycle has a state with $l<0$. Let $x^*=(0,u,v)$ be the state after it. The cycle is off the breaks, and off $\Phi$ since $f$ is constant on $\Phi$. Also $u>0$: for $u=0$ the previous state would be $(0,v,\cdot)$ with $l<0$, which is impossible in case~I and lies in $\Phi$ in case~II. The next two values are $w_1=bu+cv>0$ and $w_2=aw_1+cu>0$. In case~I the first is clear, and $w_2\le0$ would put $(w_1,0,u)$ into $\Phi$. In case~II $w_1\le0$ would put $x^*$ into $\Phi$, and the second is clear. So the cycle starts with the states
\[
s_0=(0,u,v),\qquad s_1=(w_1,0,u),\qquad s_2=(w_2,w_1,0).
\]
A chain that is close to the cycle is in $E_1$ near $x^*$ after at most one period. We observe it once per period from then on.

\paragraph{Step 1: a linear form.} Near $x^*$ in $E_1$ the map $F^q$ is one linear map $M=M_{q-1}\cdots M_0$ with $M_i\in\{A,A_0\}$. On the plane $x_1=0$ it has the eigenvalues $\mu>\varsigma>0$ with $Mx^*=\varsigma x^*$. Let $\varphi\ne0$ be a linear form with $\varphi M=\mu\varphi$. Then $\varphi(x^*)=0$, and $\varphi$ does not vanish on the plane $x_1=0$, which contains the range of $M$. So $|\varphi(x)|/|x|$ is comparable to the distance of the directions of $x\in E_1$ and $x^*$. Put $\psi_j=\varphi M_{q-1}\cdots M_j$ and $b_j=\psi_j(e_1)$. Then $\psi_0=\mu\varphi$, $\psi_j=\psi_{j+1}M_j$ and $\psi_j(s_j)=0$. If all relative one-step errors are at most $\delta$,
\begin{equation}\label{xi}
\varphi(\X_q)=\mu\varphi(\X_0)+\xi,\qquad\xi=\sum_jb_j(\eps_j+\lambda),
\end{equation}
where the sum runs over the steps $j-1\to j$ without truncation, and $\eps_j$ is a Poisson variable minus its mean, which is between $c_1|\X_0|$ and $C_1|\X_0|$. Truncated counts are exactly $0$.

\paragraph{Step 2: the noise enters.} We claim that $b_1$, $b_2$ and $b_3$ are not all $0$, where $b_3$ is counted only if the step from $s_2$ to $s_3$ is not truncated. Suppose that $b_1=b_2=0$. Then $\psi_1=(0,\beta,\gamma)$, and $\psi_1(s_1)=\gamma u=0$ gives $\psi_1=(0,\beta,0)$ with $\beta\ne0$, since $\varphi\neq0$. The step from $s_1$ is not truncated, so $\psi_1=\psi_2A$. For $\psi_2=(0,\beta',\gamma')$ this is $(\beta',\gamma',0)$, so $\psi_2=(0,0,\beta)$. The third coordinate of $\psi_3A_0$ is $0$, and that of $\psi_3A$ is $cb_3$. So the step from $s_2$ is not truncated, and $b_3=\beta/c\ne0$. In particular $q\ge4$ in this case, since for $q=3$ the step from $s_2$ leads to a zero by truncation.

\paragraph{Step 3: size of the noise.} For every $H$ there are $\pi(H)>0$ and $R(H)$ such that
\[
\Pb(\xi\ge H|\X_0|^{1/2})\ge\pi(H),\qquad\Pb(\xi\le-H|\X_0|^{1/2})\ge\pi(H)
\]
for all $\X_0$ in $U$ with $|\X_0|\ge R(H)$. Let $b_i\neq0$. Given the past, $b_i\eps_i\ge(H+1)|\X_0|^{1/2}$ has a probability bounded below, by the central limit theorem for Poisson variables, uniformly in the mean. For every other $j$ in the sum $b_j\eps_j\ge0$ has conditional probability at least $\frac14$. Multiply over the at most $q$ steps. The terms with $\lambda$ are bounded. The other sign is treated in the same way.

\paragraph{Step 4: the neighbourhood.} Let $U=\{x\in E_1\text{ near }x^*:|\varphi(x)|<\theta|x|\}$. On $U$, $\varsigma_-|\X_0|\le|\X_q|\le\varsigma_+|\X_0|$, and $\varsigma_\pm\to\varsigma$ as $\theta,\delta\to0$. If $\varsigma<1$, take $\varsigma_+<1$. Then after $O(\ln|x|)$ steps the size is below $m$, or the chain has left $U$ and Step~7 applies. Let $\varsigma\ge1$. Then $\mu>\varsigma\ge\varsigma^{1/2}$, and we take $\theta,\delta,c_3>0$ so small that
\[
\beta_0=(\mu-c_3)/\varsigma_+^{1/2}>1,\qquad\gamma_0=(\mu-c_3)/\varsigma_+>1 .
\]

\paragraph{Step 5: the climb.} Let $Y_k=|\varphi(\X_{kq})|/|\X_{kq}|^{1/2}$, and let $\xi_{k+1}$ be the noise in~\eqref{xi} for the period that starts at time $kq$. If $|\xi_{k+1}|\le c_3|\varphi(\X_{kq})|$, then $Y_{k+1}\ge\beta_0Y_k$, and $|\varphi|/|\X|$ grows by a factor of at least $\gamma_0$. This fails with probability at most $C\exp(-c_4Y_k^2)$, by the tails of Poisson variables, since $Y_k\le\theta|\X_{kq}|^{1/2}$ in $U$. So from $Y\ge H$ on, the $i$-th period is the first failure with probability at most $C\exp(-c_4H^2\beta_0^{2i})$. Fix $H$ so large that the sum of these numbers is at most $\frac12$. A climb without failure that starts at $\X$ leaves $U$ after at most $\ln(\theta|\X|^{1/2}/H)/\ln\gamma_0+1$ periods, since $\gamma_0$ already includes the growth of the size.

\paragraph{Step 6: restarts.} A \emph{trial} is one period that leads to $Y\ge H$, followed by a climb. By Step~3 with $H\max(1,\varsigma_+^{1/2})$ in place of $H$, and with the sign of $\xi$ equal to that of $\varphi$, the first period succeeds with a probability bounded below. So a trial succeeds with probability at least some $p_1>0$. The length $L$ of a failed trial, in periods, satisfies $\Pb(\text{failure},L>i)\le C\exp(-c_4H^2\beta_0^{2i-2})$. So there is $\eta>0$ with $\E[e^{\eta L};\text{failure}]\le1-p_1/2$, uniformly over the starting states in $U$ of size at least $m$. The total length $T_f$ of the failed trials satisfies $\E e^{\eta T_f}\le2/p_1$, so $\Pb(T_f>\ln|x|)\le(2/p_1)|x|^{-\eta}$. Before the successful trial the size is at most $|x|^{C_5}$, so this trial takes $O(\ln|x|)$ periods. So, up to a probability of at most $C|x|^{-\eta}$, the chain leaves $U$ within $O(\ln|x|)$ steps, or its size falls below $m$ earlier.

\paragraph{Step 7: after the exit.} In one period $|\varphi|/|\X|$ grows at most by a constant factor, so at the exit the direction is in $E_1$ with $\theta\le|\varphi(x)|/|x|\le C_8\theta$. For small $\theta$ no other fixed direction of $F^q$ lies between it and $x^*$. Points of $E_1$ near $x^*$ have complete backward orbits under $F^q$, since $x^*$ repels, so they belong to $K$, hence to $\partial K$. The next fixed point $y$ of $f^q$ on this side attracts from the side of $x^*$, so its cycle is not repelling, and by assumption it is attracting. Since $f^q$ is monotone, the points between move to $y$ without passing another repelling point and reach $G$ in a bounded number of steps, uniformly by compactness. The same holds for orbits with relative errors $\delta$, if $\delta$ is small compared with $\theta$. So the chain enters $G$ and does not return to $U$.

\paragraph{Step 8: total time.} The chain visits $\Nb$, $U$ and $G$ in this order, each at most once, with bounded transit times. The sizes at the entries are at most $|x|^{C_9}$, so each stay takes $O(\ln|x|)$ steps until the size is below $m$. This proves~\eqref{claim} with $\kappa=\min(\eta,1)/2$.\qed

\section{One coefficient zero}

\begin{proposition}\label{zero}
Let $c>1$, and let one of $a,b$ be $0$ and the other negative. Then the chain is transient.
\end{proposition}
\begin{proof}
Let $\kappa$ be the nonzero one of $|a|,|b|$. Call the state $(0,Q,N)$ for $a=0$, and $(Q,0,N)$ for $b=0$, the \emph{pair} $(N,Q)$. The next two values that matter are $N'\sim\Poi((cN-\kappa Q+\lambda)_+)$ and $Q'\sim\Poi(cQ+\lambda)$.

\emph{Normal round, $N'\ge\lambda/\kappa$.} The argument $-\kappa N'+\lambda$ of the remaining value is at most $0$, so this value is $0$, and the state is the pair $(N',Q')$.

\emph{Swap, $N'<\lambda/\kappa$.} Let $Q'$ be larger than a suitable constant. For $a=0$ the state $(Q',N',0)$ is followed by $Z\sim\Poi(-\kappa N'+\lambda)$ and then by $0$, and $(0,Z,Q')$ is the pair $(Q',Z)$. For $b=0$ the value after $N'$ is $Z\sim\Poi(-\kappa N'+\lambda)$, then $Q'\sim\Poi((-\kappa Z+cQ+\lambda)_+)$, then $0$, then $Z'\sim\Poi(cZ+\lambda)$, and the state is the pair $(Q',Z')$.

Put $k=2\kappa/(c-1)$, $c_1=(1+c)/2$, $c_2=(1+c_1)/2$ and $S=N+kQ$. In a round the mean of $N'+kQ'$ is at least $cN+(kc-\kappa)Q=cN+kc_1Q\ge c_1S$, in a swap with $b=0$ minus a term $k\kappa Z$, which is at most $C S^{1/4}$ with probability at least $1-C/S$. The variance is at most $C(S+1)$. So $S'\ge c_2S$ with probability at least $1-C/S$. After a swap $N'<\lambda/\kappa$, so $Q'\ge S/(2k)$ for large $S$, and the new pair has a first component of at least $S/(2k)$ and a second one of at most $S^{1/4}$, with probability at least $1-C/S$. Fix $j$ with $c_2^j\ge4k$. In the next $j$ rounds the second component is at most $S^{1/2}$ and the first one grows by a factor of at least $c_2$ per round, up to probability $C/S$. So there is no further swap in these rounds, and $S$ has at least doubled at their end.

Hence $S$ grows geometrically over blocks of bounded length, and the $i$-th block fails with probability at most $Cq_0^{-i}/S$, $q_0>1$. A visit to $0$ within a block, followed by a size of at least $S$ at its end, has probability at most $C/S$. The sum is smaller than $\frac12$ for large $S$. Large pairs are reached from $0$: draw $N$. For $a=0$ the chain goes through $(Q,N,0)$ to $(0,Q,N)$, and for $b=0$ through $(0,N,0)$ to $(Q,0,N)$.
\end{proof}

For $c<1$ and $a,b\le0$ the chain is geometrically ergodic by~\cite[Theorem~2.1]{C1}, which assumes $a_++b_++c_+<1$.

\section{The undecided set and the proof of Theorem~\ref{main}}\label{undecided}

For $c>0$, $ab<0$ let $\Sigma_1$ be the set of parameters with $\chi=0$ in Theorem~\ref{D}(i) or (ii), together with $r=1$ in Theorem~\ref{B} and $b=1$ in case~I with $ab+c\le0$. Let $\Sigma_2$ be the set of the parameters with $\omega$ rational and no flat arc for which the condition of Theorem~\ref{D}(iii) fails or $\chi=0$. It contains all undecided parameters of Theorem~\ref{D}(iii).

\begin{proposition}\label{null}
The sets $\Sigma_1$ and $\Sigma_2$ are Lebesgue null sets, and their union has empty interior.
\end{proposition}
\begin{proof}
Given a cycle, let $w$ be its word, with the letter $0$ where $l\le0$ and $1$ otherwise, and $M=M_w$ the product of the matrices $A_0$ and $A$.

\emph{$\Sigma_1$.} If a cycle has growth $0$, then $\det(I-M_w)=0$. This is a polynomial in $a,b,c$ that equals $1$ at $a=b=c=0$, so its zero set is a null set, and there are countably many words. For irrational $\omega$ put $\chi^*=\limsup\frac1n\ln|F^ne_1|$. This is a Borel function of $(a,b,c)$ that equals $\chi$ there and changes by $\ln s$ along the scaling curves $(sa,s^2b,s^3c)$. So its zero set meets each such curve at most once, and it is a null set by Fubini's theorem in the coordinates $(ac^{-1/3},bc^{-2/3},c^{1/3})$. The remaining parts lie in the planes $a+b+c=1$ and $b=1$.

\emph{$\Sigma_2$.} If $\Phi$ is empty, then $e_3\notin K$ in case~II and $e_2\notin K$ in case~I. So in every cycle the zeros are isolated and the blocks of ones have length at least $2$: a state $(0,v,0)$ is excluded in case~I, and in case~II it is followed by $e_3$. Let $k_1,\dots,k_m$ be the lengths of the blocks. The non-zero eigenvalues $\mu,\varsigma$ of $M$ satisfy $\mu+\varsigma=\tr M$ and $\mu\varsigma=e_2(M)$, where $e_2$ is the second elementary symmetric function of the eigenvalues. Computing on $\Lambda^2\R^3$ gives
\begin{equation}\label{e2}
e_2(M)=\prod_{i=1}^mc^2y_{k_i-2},\quad y_{-2}=y_{-1}=0,\ y_0=1,\ y_n=-by_{n-1}-acy_{n-2}+c^2y_{n-3}.
\end{equation}

(1) \emph{A cycle off the breaks with derivative $1$.} Then $\mu=\varsigma$, and $(\tr M)^2-4e_2(M)=0$. At $a=b=1$, $c=0$ this polynomial is $(\tr M)^2>0$.

(2) \emph{A cycle through a break.} Start the word there, with first letter $0$. Then $x$ is an eigenvector of $M$ with $l(x)=0$, so the determinant of the matrix with the rows $l,lM,lM^2$ vanishes. Suppose that it vanished identically. Then for all parameters the kernel of $l$ contains an eigenvector of $M$. Take $a=b=1$ and small $c>0$. The kernel of $M$ is spanned by $e_3$, and $l(e_3)=c\ne0$. The eigenvector for $\mu$ tends to a nonnegative vector $v$ as $c\to0$ that is not a multiple of $e_3$, and $l(v)>0$. So $l(x)=0$ for the eigenvector $x$ for $\varsigma=O(c^{2m})$. Let $M'$ be the product in which the first letter is changed to $1$. Then $M'x=Mx=\varsigma x$, because $l(x)=0$. For $m=1$ we have $M'=A^q$. For small $c$ the roots of $P$ have distinct moduli, so the eigenvectors of $A^q$ are $(z^2,z,1)$ with $P(z)=0$, where $l=z^3\ne0$, a contradiction. For $m\ge2$ both $M$ and $M'$ have the eigenvalue $0$ and share the eigenvalue $\varsigma$, so $e_2(M')-e_2(M)=\varsigma(\tr M'-\tr M)=O(c^{2m})$. But $M'$ has $m-1$ blocks, so $e_2(M')$ has the exact order $c^{2m-2}$ by~\eqref{e2}, as $y_n=(-1)^n$ at $b=1$, $c=0$. This is a contradiction.

(3) \emph{$\Phi$ is one point $x$.} Then $l(x)=0$. In case~II $x=c_3=F(c_2)$, so $c_2=A^{-2}e_3$, and in case~I $x=c_2=F^2(c_3)$, so $c_3=A^{-3}e_2$. By the proof of Lemma~\ref{flat} the backward orbit of this break under $A^{-1}$ stays in $\partial K$ until it meets $E_1$, which happens. The first coordinate of $A^{-2}e_3$ is $1$, and that of $A^{-3}e_2$ is $-a/c>0$. So the first coordinate of $A^{-n}e_3$ or of $A^{-n}e_2$ vanishes for some $n\ge3$. This is a polynomial condition after multiplication by a power of $c$. It is not trivial: for $a=b=-1$ and $c=1$ we have $A^{-1}(y_1,y_2,y_3)=(y_2,y_3,y_1+y_2+y_3)$, and the first coordinates of $A^{-n}e_3$ and $A^{-n}e_2$ are positive for all $n\ge3$.

(4) \emph{None of (1) to (3).} Then the condition of Theorem~\ref{D}(iii) holds and $\chi=0$, so $\det(I-M_w)=0$ for the word of some cycle.

So $\Sigma_2$ lies in a countable union of zero sets of nonzero polynomials. A set with interior points is not a null set, which proves the last claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The rows of Table~\ref{tab} for $c\le0$ are in~\cite{S} and~\cite{C2}. For $c>0$, $a,b\ge0$ see~\cite[Theorem~2.1 and Appendix~A]{C1}. For $a,b\le0$ see~\cite[Theorem~2.1 and Proposition~2.4]{C1} and Proposition~\ref{zero}. In case~I with $ab+c\le0$ the chain is geometrically ergodic for $b<1$ by~\cite[Theorem~3]{S}. For $b>1$ and $ab+c<0$ it is transient by~\cite[Proposition~2.4]{C1}, and for $ab+c=0$ and $b>1$ the number $\sqrt b>1$ is a root of $P$, so Theorem~\ref{A} applies. The last two rows are Theorems~\ref{A}, \ref{B} and \ref{D}. The undecided parameters for $c\le0$ and for $c>0$, $ab\ge0$ lie in the planes $c=0$, $b=1$, $a+b+c=1$ and $c=1$. Together with Proposition~\ref{null} the undecided set is a null set, so it has empty interior.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{shape}]
Along a scaling curve the signs of $a$, $b$ and $ab+c$, the relation between $c$ and $r^3$ and the signs of $l$ along orbits do not change, and the growths increase by $\ln s$. So the parameters not covered below form a union of scaling curves. In case~I with $ab+c<0$ or $ab+c=0$, $s^*=b^{-1/2}$. In Theorem~\ref{B} $s^*=1/r$. In Theorem~\ref{D} $s^*=e^{-\chi}$, which is smaller than $1/r$, and for $s\ge1/r$ the chain is transient. The curves on which the condition in Theorem~\ref{D}(iii) fails form a null set by Proposition~\ref{null}.
\end{proof}

\section{Numerical checks}

The script is \texttt{laif/hawkes-memory-three-classification/sim/check.py} in \url{https://github.com/ssenge/LAIF}. For $300$ random triples with $c>0$ and $ab<0$ and $30$ starts each, without three triples with $c$ within $3\,\%$ of $r^3$, the largest growth rate of the fluid map is $\frac12\ln b$ in case~I with $ab+c\le0$ and $\ln r$ for $c\le r^3$. For $c>r^3$ it is larger than $\ln r$ and the same from all starts, within $0.005$. For $114$ random triples with a pattern of Theorem~\ref{Cthm}, with $k$ up to $19$, the growth rate has the predicted sign at $0.99$ and $1.01$ times the predicted $s^*$. Simulations of the chain were made on five scaling curves, with $\lambda=1$ and $300$ runs of $1500$ steps from $(300,0,0)$. The sum of the last three counts exceeds $100\,000$ in no run at $0.97\,s^*$ and in all runs at $1.03\,s^*$.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}